\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163F48}
\definecolor{link}{HTML}{075953}
\definecolor{muted}{HTML}{4F6468}
\usepackage[unicode,colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Lower bounds for the span of three powerful numbers (Erd\H{o}s Problem \#364)},
  pdfauthor={},pdfsubject={Number theory},pdfkeywords={powerful numbers, gaps, joint radical, Wronskians}}
\makeatletter
\def\ps@spacing{%
  \def\@oddhead{\vbox{\color{muted}\small
    \hbox to\textwidth{\textsc{The span of three powerful numbers}\hfil Erd\H{o}s Problem \#364}%
    \vskip 4pt\hrule height .25pt}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot
  \def\sectionmark##1{\markright{\thesection\quad ##1}}%
  \def\subsectionmark##1{}}
\makeatother
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem*{rem}{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cB}{\mathcal B}
\newcommand{\cW}{\mathcal W}
\newcommand{\eps}{\varepsilon}
\newcommand{\J}{\mathrm{J}_2}
\newcommand{\ord}{\operatorname{ord}}
\DeclareMathOperator{\rad}{rad}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Lower bounds for the span of three powerful numbers\par}
\vspace{4pt}
{\Large\bfseries\color{ink} (Erd\H{o}s Problem \#364)\par}
\vspace{8pt}
{\small\color{muted} Revised manuscript \quad 16 December 2026}
\end{center}
\begin{abstract}
Let $x<y<z$ be powerful positive integers, $b=z-x$ and $h=\min(y-x,z-y)$. From the joint radical inequality for two rational points on the projective line marked at $0,1,\infty$, we deduce $b>x^{1/5+\delta}$ for all sufficiently large $x$ and $b^3h^2\gg x\gcd(x,y,z)^2$. The gain $\delta>0$ is given in terms of the degree of one exceptional polynomial. If $h\le x^\delta$, then either $b>x^{2/5+\delta}$ or $h$ is even, $y=x+h$ and $2(2b-h)^3=27zh^2$. Thus a gap of one forces the larger exponent. For a gap of two the limit inferior of $b^3/x$ is $27/4$, with equality in the cubic relation attained by an unconditional Pell family. We also treat $r$-full integers and obtain the sharp limiting span exponent $1/4$ when no prime occurs exactly three times in any entry. The proof uses Wronskians on exceptional curves and a classification of polynomials with two long gaps in their coefficients.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 11N25. Secondary 11J97, 11G50.\par}

\section{The spacing problem}\label{sec:intro}

A positive integer is \emph{powerful} if every prime factor occurs at least twice. Write $1=u_1<u_2<\cdots$ for these integers. The Pell equation $a^2-8v^2=1$ gives infinitely many pairs $8v^2,a^2$ at distance one. Erd\H{o}s \cite[p.~31]{erd} asked how close three powerful numbers can be. His conjecture $u_{j+2}-u_j>u_j^c$ for some $c>0$ appears in the remarks on Problem \#364 \cite{bloom}.

For any three positive integers $x<y<z$ set
\[
         b=z-x,\qquad h=\min(y-x,z-y),\qquad g=\gcd(x,y,z).
\]
Our arithmetic input is the joint radical inequality \eqref{eq:joint} stated in Section~\ref{sec:input}.

\begin{thm}[Arbitrary gaps]\label{th:main}
Assume \eqref{eq:joint}. For some absolute $\delta>0$, all powerful $x<y<z$ with sufficiently large $x$ satisfy
\begin{equation}\label{eq:main}
                    b>x^{1/5+\delta},\qquad b^3h^2\gg xg^2 .
\end{equation}
Moreover, if $T(m)=\prod_{v_p(m)=3}p$, then for every $\eps>0$ and all sufficiently large $x$,
\begin{equation}\label{eq:third}
                      (bh)^2 T(x)T(y)T(z)>x^{1-\eps}.
\end{equation}
\end{thm}

In particular, using natural logarithms,
\begin{equation}\label{eq:lambda}
           \frac15<\lambda:=\liminf_{j\to\infty}
             \frac{\log(u_{j+2}-u_j)}{\log u_j}\le\frac14 .
\end{equation}
The lower bound follows from \eqref{eq:main}. Decreasing $c>0$ handles the initial indices in Erd\H{o}s's conjecture since every span is at least two. An unconditional construction in Section~\ref{sec:input} gives the upper bound. By \eqref{eq:third} the exponent $1/4$ is optimal for triples with $T(x)T(y)T(z)=1$. The value of $\lambda$ remains undetermined.

\begin{thm}[One small gap]\label{th:small}
Assume \eqref{eq:joint}. With the same choice of $\delta$ as above, let $x<y<z$ be powerful, with $x$ sufficiently large and $h\le x^\delta$. Then either
\begin{equation}\label{eq:large}
                              b>x^{2/5+\delta}
\end{equation}
or $h$ is even, $y=x+h$ and
\begin{equation}\label{eq:sharp}
                         2(2b-h)^3=27zh^2 .
\end{equation}
In the second case there is a rational $t>1$ with
\begin{equation}\label{eq:param}
            (x,y,z)=\frac h2\big((t-1)(2t+1)^2,\ (t+1)(2t-1)^2,\ 4t^3\big).
\end{equation}
\end{thm}

Section~\ref{sec:input} specifies a common $\delta$ using one degree bound in \eqref{eq:joint}. No numerical starting threshold is asserted. In the exceptional case the third number is necessarily \emph{above} the closest pair.

\begin{cor}[Sharpness at gap two]\label{cor:two}
Under the hypotheses of Theorem~\ref{th:small}, one has $2(2b-h)^3\ge27zh^2$. If $h=1$ then \eqref{eq:large} holds. For $h=2$,
\[
           \liminf_{\substack{x<y<z\ {\rm powerful}\\ x\to\infty,\ h=2}}
                         \frac{b^3}{x}=\frac{27}{4}.
\]
This also holds for triples of consecutive terms of $(u_j)$.
\end{cor}
\begin{proof}
Under \eqref{eq:large}, $b^3/(zh^2)\to\infty$. Indeed use $z\le2x$ if $b\le x$, and $z<2b$ otherwise. Since $2b-h\ge b$, this proves the inequality outside \eqref{eq:sharp}. The odd gap $h=1$ excludes the equality case. For $h=2$ the inequality gives $4(b-1)^3\ge27z$.

Here is an unconditional family attaining equality. For $j\ge0$ write
\[
       a_j+v_j\sqrt3=(1+\sqrt3)(2+\sqrt3)^j,\qquad
       t=a_j^2+1=3v_j^2-1.
\]
The last equality follows by taking norms. The three numbers
\begin{align*}
       x=4t^3-3t-1&=\big(a_j(2t+1)\big)^2,\\
       y=4t^3-3t+1&=27\big(v_j(2v_j^2-1)\big)^2,\\
       z&=4t^3
\end{align*}
are powerful. The first triple is $(25,27,32)$. We have $h=2$, $b=3t+1$ and $b^3/x\to27/4$.

To see consecutiveness for all sufficiently large $j$, Theorem~\ref{th:main} excludes any further powerful number between $x$ and $y$ or within distance two to the right of $y$. For any other powerful $z'$ between $y$ and $z$, Theorem~\ref{th:small} applied to $x,y,z'$ forces \eqref{eq:param} with the same $h$ and $x$, since $z'-x=O(x^{1/3})$. The function $4t^3-3t-1$ is strictly increasing for $t>1$, so $z'=z$.
\end{proof}

\subsection*{Relation to earlier work}
The headline question in \href{https://www.erdosproblems.com/364}{Problem \#364} asks whether three consecutive \emph{integers} can all be powerful. An asymptotic bound on the span cannot settle the remaining finite range. The explicit argument of OpenAI \cite[Theorems 1.1 and 1.2]{emw} treats arithmetic progressions $m-d,m,m+d$ and gives $d\ge3$ and $d>m^{1-3/\sqrt{10}}/52$. For equal gaps the asymptotic exponent $1/2-\eps$ follows from ordinary $abc$ by work of Chan \cite[Section 4]{chan} and of Bajpai, Bennett and Chan \cite{bbc}. Van Doorn \cite{doorn} uses a Pell equation for progressions of span comparable to $\sqrt{x}$. Our examples above have unequal gaps.

For arbitrary gaps, Granville \cite[Theorem 7]{gran} deduced $u_{j+2}-u_j\to\infty$ from ordinary $abc$. The first version \cite{v1} gave an unspecified positive exponent using a uniform estimate for moving quartics. Appendix~\ref{app:v1} recovers its assertion about simple prime factors and explains the relation between the two inputs. No implication from ordinary $abc$ alone to the joint inequality is used.

\subsection*{Method}
The two fractions measuring distances from one endpoint have a common numerator or a common denominator before reduction. Counting their prime divisors jointly forces any sequence violating our bounds onto one fixed curve. The difficulty is to keep the exponents on that curve. We compare the orders of contact at $[1:1:1]$ with the degrees of Wronskians of local roots of the three coordinates. In the small-gap range the closest pair determines a rational function with two poles after a possible double cover. The third coordinate then leads to a polynomial whose coefficients vanish in two long intervals. The borderline case at $2/5$ exists over $\C$ and is excluded by rationality.

\section{Input and higher orders}\label{sec:input}

Write $\rad n=\prod_{p\mid n}p$ for $n>0$. We state the input in full to specify how primes shared by two fractions are counted.

\paragraph{Joint radical inequality.}
For every rational $0<\rho<1$ there exist a nonzero $\Psi\in\Q[T_1,T_2]$ and a constant $C_\rho$ such that, for integers $0<a_i<c_i$ with $\gcd(a_i,c_i)=1$ and $\Psi(a_1/c_1,a_2/c_2)\ne0$,
\begin{equation*}\tag{\(\J\)}\label{eq:joint}
  (1-\rho)\log(c_1c_2)
    \le \log\rad\!\left(\prod_{i=1}^2 a_i(c_i-a_i)c_i\right)+C_\rho .
\end{equation*}
A prime common to the two triples contributes just once. The polynomial is fixed \emph{before} the two fractions are chosen.

This is the case $m=2$ of van Rijn's rational formulation \cite[eq.~(1)]{rvr} of the OpenAI joint radical theorem \cite{joint}. It also follows from the truncated Vojta inequality \cite[Theorem A]{voj} on $(\PP^1)^2$ with the three marked fibers in each direction. Indeed $K+D$ has bidegree $(1,1)$ and the reduced boundary gives precisely the single radical in \eqref{eq:joint}, up to finitely many primes. We use \eqref{eq:joint} as the sole arithmetic hypothesis in the main argument. Fixing the second fraction so that $\Psi(T_1,a_2/c_2)$ is nonzero gives ordinary $abc$ over $\Q$, since the remaining exceptional fractions form a finite set.

\paragraph{An admissible exponent gain.}
Fix one choice of $\Psi$ in \eqref{eq:joint} at $\rho=1/100$, and let $D_0\ge1$ be any integer upper bound on its total degree. In both Theorems~\ref{th:main} and \ref{th:small} one can take
\begin{equation}\label{eq:gain}
                          \delta=\frac1{40D_0}.
\end{equation}
The point is that the same fixed exceptional set suffices for both strict improvements. Appendix~\ref{app:degree} describes one explicit, very large $D_0$ from the linear forms theorem underlying \eqref{eq:joint}. No bound on the coefficients of $\Psi$ is required for \eqref{eq:gain}.

\subsection*{A common statement for all orders}
Fix an integer $r\ge2$. An integer is $r$-full if all its positive prime valuations are at least $r$. Put
\[
 L=r^2+1,\qquad A=(r-1)^2=L-2r,\qquad
 T_r(m)=\prod_{r<v_p(m)<2r}p^{\,2r-v_p(m)} .
\]
In particular $T_2=T$. We write $\gg_r$ for a lower bound up to a positive constant depending only on $r$.

\begin{thm}\label{th:orders}
Assume \eqref{eq:joint}. For some $\delta_r>0$ and all triples of $r$-full positive integers with $x$ sufficiently large,
\begin{align}
                 b&>x^{A/L+\delta_r},\label{eq:orders1}\\
       b^{L-r}h^r&\gg_r x^A g^r .\label{eq:orders2}
\end{align}
For every $\eps>0$ and all sufficiently large $x$ one also has
\begin{equation}\label{eq:orders3}
              (bh)^r T_r(x)T_r(y)T_r(z)>x^{2r-3-\eps}.
\end{equation}
\end{thm}

The first bound gives exponents strictly greater than $1/5,2/5,9/17$ at orders $2,3,4$, respectively. At $r=2$ the theorem gives Theorem~\ref{th:main}. In \eqref{eq:orders3} primes of order $r$ or at least $2r$ carry no penalty. In particular a prime occurring five times causes no loss for powerful numbers.

\paragraph{Sharpness under the multiplicity restriction.}
When $T_r(x)T_r(y)T_r(z)=x^{o(1)}$, \eqref{eq:orders3} and $h\le b$ give $b\ge x^{1-3/(2r)-o(1)}$. The limiting exponent is optimal even when this product equals one. Set $a=2^{2r+1}$ and $c=3^{2r+1}$. There are arbitrarily large positive integers $q$ and integers $v,w$ with
\[
      |qa^{-1/r}-v|\le q^{-1/2},\qquad |qc^{-1/r}-w|\le q^{-1/2}.
\]
Indeed place the first $M^2+1$ multiples of $(a^{-1/r},c^{-1/r})$ modulo one, including zero, in $M^2$ equal boxes and subtract two. The resulting $q\le M^2$ are unbounded by irrationality.

The three numbers $q^r,av^r,cw^r$ are distinct for large $q$, as seen from their valuations at $2,3$ modulo $r$. Every positive valuation equals $r$ or is at least $2r$. Their $r$th roots are within $O_r(q^{-1/2})$ of $q$, so their span is $O_r(q^{r-3/2})$. For $r=2$ the first three powerful numbers starting at the least of these three have no larger span. This proves the upper bound in \eqref{eq:lambda}.

One can also take $h=1$ with $T(x)T(y)T(z)=1$ and $b=O(\sqrt{x})$. Take unbounded positive Pell solutions $q^2-32v^2=1$ and round $q/\sqrt{243}$ to the nearest integer $w$. Use $q^2,32v^2,243w^2$ as above. Thus the limiting exponent for this restricted unit-gap problem is exactly $1/2$.

\section{Primitive triples}\label{sec:prim}

We use primitive projective coordinates to pass from integers to curves. Dividing by $g$ may destroy $r$-fullness at primes dividing $g$. We record these valuations by two weights. For $i\ge0$ let
\[
 d(i)=\begin{cases}r-i&0<i<r,\\0&\text{otherwise},\end{cases}
 \qquad
 \omega(i)=\begin{cases}2r-i&0<i<2r,\ i\ne r,\\0&\text{otherwise}.\end{cases}
\]
For example, $d(i)/r$ and $\omega(i)/r$ bound the pole orders of the first and second derivatives of a local $r$th root at a zero of order $i$. The value $\omega(r)=0$ reflects the fact that the root is then analytic.

For a primitive triple, meaning $g=1$, sort the three valuations at $p$ into $(0,i_p,j_p)$ with $0\le i_p\le j_p$. Define
\begin{align*}
 w_1(i,j)&=r\max(d(i),d(j)),&
 w_2(i,j)&=\min(3r,\omega(i)+\omega(j)),\\
 U_1&=\prod_p p^{w_1(i_p,j_p)},&
 U_2&=\prod_p p^{w_2(i_p,j_p)} .
\end{align*}
For $r=2$, $U_1$ is the square of the product of primes that occur exactly once in at least one entry, each such prime being counted just once in that product.

\begin{prop}\label{prop:primitive}
Assume \eqref{eq:joint}. For arbitrary primitive positive triples $x<y<z$, some $0<\nu_r<1/2$ gives, for all sufficiently large $x$,
\begin{equation}\label{eq:primitive1}
                        b^L U_1>x^{A+\nu_r}.
\end{equation}
For $r=2$ one may take $\nu_2=1/(8D_0)$. For every $\theta>0$ we have
\begin{equation}\label{eq:primitive2}
                 b^{L-r}h^r U_1^{1+\theta}\gg_{r,\theta}x^A .
\end{equation}
For every $\eps>0$ and all sufficiently large $x$ we have
\begin{equation}\label{eq:primitive3}
                            (bh)^r U_2>x^{2r-3-\eps}.
\end{equation}
\end{prop}

\begin{proof}[Proof of Theorem~\ref{th:orders} from Proposition~\ref{prop:primitive}]
Put $x'=x/g$, $y'=y/g$, $z'=z/g$. Both gaps scale by $1/g$. Each positive valuation of $g$ is at least $r$, since $x,y,z$ are $r$-full. At such primes the weights are at most $r(r-1)$ and $3r$, respectively. At primes not dividing $g$, all positive valuations are still at least $r$. Hence
\[
             U_1(x',y',z')\le g^{r-1},\qquad
             U_2(x',y',z')\le g^3 T_r(x)T_r(y)T_r(z).
\]
For large $x'$, \eqref{eq:primitive1} gives $b^L>x^{A+\nu_r}g^{r+1-\nu_r}$, so $\delta_r=\nu_r/L$ works. In particular $\delta_2=1/(40D_0)$. Choosing $\theta=1/(r-1)$ in \eqref{eq:primitive2} gives
\[
           (b/g)^{L-r}(h/g)^r g^r\gg_r (x/g)^A.
\]
This is \eqref{eq:orders2}. Substitution into \eqref{eq:primitive3} gives \eqref{eq:orders3} with an extra factor $g^\eps$ on the right. When $x'$ is bounded, $b,h\ge g\gg x$ settle the assertions directly.
\end{proof}

\subsection*{Forcing a curve}
The next calculation will be used twice. Throughout a sequence with $x\to\infty$ put
\[
         H=\log z,\quad B=\log b,\quad E=\log h,\quad
         P_0=\log D_r(xyz),\qquad D_r(v)=\prod_p p^{d(v_p(v))}.
\]
We have $(\rad v)^r\le vD_r(v)$. For primitive triples,
\begin{equation}\label{eq:P}
             rP_0\le\log U_1,\qquad P_0\le\log U_2 .
\end{equation}
Indeed $d(i+j)\le\max(d(i),d(j))$ and $d(i)+d(j)\le w_2(i,j)$.

\begin{lem}\label{lem:curve}
Suppose that for some fixed $\xi>0$,
\begin{equation}\label{eq:off}
        B\le(1-\xi)H,\qquad r(B+E)+P_0\le(2r-3-\xi)H .
\end{equation}
Under \eqref{eq:joint} the points $[x:y:z]$ satisfying these inequalities with $x$ sufficiently large lie on a finite union of fixed plane curves over $\Q$. If $2r\rho<\xi$ and $\deg\Psi\le D_0$ at this $\rho$, each curve can be taken of degree at most $2D_0$.
\end{lem}
\begin{proof}
Use as pivot the outer endpoint of a closest pair. When $y-x=h$ take $x/z,x/y$, and otherwise take $x/z,y/z$. The absolute differences in the two comparisons are $b,h$. Reduce the two fractions by the respective gcds $g_1,g_2$. Since $\log x=H+o(1)$, the denominators have size $\asymp z/g_i$. The differences from one have numerators $b/g_1,h/g_2$. Off the exceptional polynomial of \eqref{eq:joint},
\begin{align*}
 (1-\rho)(2H-\log(g_1g_2))
   &\le \log\rad(xyz)+B+E-\log(g_1g_2)+O_\rho(1)\\
   &\le (3H+P_0)/r+B+E-\log(g_1g_2)+O_\rho(1).
\end{align*}
Thus $(2r-3-2r\rho)H\le r(B+E)+P_0+O_\rho(1)$. Fix a rational $0<\rho<\xi/(2r)$. For large $H$ this contradicts \eqref{eq:off}. Each choice of the two fractions is a birational coordinate system on the projective torus, so clearing denominators gives a nonzero homogeneous polynomial. For the prescribed degree bound multiply by $z^{D_0}y^{D_0}$ for the first choice and by $z^{D_0}$ for the second. This argument does not require primitivity.
\end{proof}

\begin{lem}\label{lem:failures}
Failure of any assertion of Proposition~\ref{prop:primitive} gives a sequence of primitive triples with $x\to\infty$ satisfying \eqref{eq:off} and, respectively,
\begin{align}
     b^L U_1&\le x^{A+\mu+o(1)},\label{eq:fail1}\\
     b^{L-r}h^r U_1^{1+\theta}&=o(x^A),\label{eq:fail2}\\
     (bh)^r U_2&\le x^{2r-3-\eps}.\label{eq:fail3}
\end{align}
Here $\mu=1/(8D_0)$ if $r=2$ and $\mu=0$ otherwise. The parameters $\theta>0$ or $\eps>0$ are fixed in the last two cases.
\end{lem}
\begin{proof}
For the first case take failures at the stated $\nu_2$ if $r=2$, and otherwise at $\nu_r=1/k$ with $x\ge k$ for $k\ge3$. In the second case bounded $x$ cannot make the ratio to $x^A$ tend to zero. In either case $A+\mu<L-r$ bounds $B/H$ away from one. By $E\le B$, $2r\le L\le2r^2$ and \eqref{eq:P},
\[
 r(B+E)+P_0
 \le\frac{2r}{L}\big((L-r)B+rE+\log U_1\big)
 \le \frac{2r(A+\mu)}L H+o(H).
\]
The margin $(r^2-3-2r\mu)/L$ is positive. In particular, at $r=2$ it is at least $1/10$, so in \eqref{eq:fail1} we can take $\xi=1/12$, $\rho=1/100$ and obtain a curve of degree at most $2D_0$.

In the last case the second part of \eqref{eq:off} follows from \eqref{eq:P}. For $r=2$ the first part is immediate. For $r\ge3$ take the closest pair $u<v$. Apply ordinary $abc$ to $u+h=v$ after dividing by $\gcd(u,v)$. The loss from reducing the denominator is absorbed by the same divisor of $h$, giving for small fixed $\gamma>0$
\[
 (r-2-r\gamma)\log v
      \le rE+\log(D_r(u)D_r(v))+O_\gamma(1)
      \le rE+\log U_2+O_\gamma(1).
\]
Consequently $rB\le(r-1+r\gamma)\log x+O_\gamma(1)$, which suffices.
\end{proof}

\section{Heights on the exceptional curve}\label{sec:curve}

Take any \emph{primitive} sequence as in Lemma~\ref{lem:curve} with $x\to\infty$. By passing to a subsequence we may fix the pivot and an irreducible component over $\Q$. Its projective points are distinct after discarding repetitions, by primitivity. The component is geometrically integral, since otherwise its rational points would lie in the finite intersections of conjugate components. Omit the finitely many singular image points and let $C$ be the smooth projective normalization.

Pull back the plane coordinates to sections $F_1,F_2,F_3$ of a line bundle $\cL$ of degree $D>0$ on $C$, where $D$ is the degree of the plane component. They have no common zero. In this order the coordinates are the endpoint opposite the pivot, the middle entry, and the pivot itself. Thus the absolute coordinate differences from the third entry are $b,h$. For the corresponding $P\in C(\Q)$ put $\tau=H/D$. Primitivity gives $h_{\cL}(P)=H+O(1)$.

\subsection*{The marked curve inequality}
For a reduced effective divisor $M$ defined over $\Q$, write $N_M(P)$ for the sum of $\log p$ over good primes where $P$ reduces to a point of $M$. We omit a fixed finite set of primes large enough to work with smooth models and disjoint geometric marks. We use standard logarithmic Weil heights \cite[Part B]{hs}. For every fixed rational divisor $J$,
\begin{equation}\label{eq:height}
                       h_J(P)=(\deg J)\tau+o(\tau).
\end{equation}
Indeed compare $J$ with rational multiples of $\cL$ just below and just above the degree ratio, clear denominators and use the lower bound for the height of an ample divisor. For an effective divisor, its nontruncated finite count is bounded above by its height up to $O(1)$, since the omitted local heights are bounded below.

We will use the following consequence of ordinary $abc$ on a curve of genus $g_C$ \cite{vf},
\begin{equation}\label{eq:curveabc}
                  (2g_C-2+\deg M)\tau\le N_M(P)+o(\tau).
\end{equation}
The estimate holds along points of unbounded height avoiding fixed marks. We recall the reduction to account for every marked point.

Choose a Belyi map $\phi:C\to\PP^1$ over $\Q$ with all branch values and all images of $M$ in $\{0,1,\infty\}$. To construct one, start with a nonconstant rational function over $\Q$ and a finite Galois-stable set containing its branch values, the images of $M$ and infinity. Postcompose with the monic polynomial whose simple roots are the nonrational members. This sends them to zero and creates fewer nonrational critical values than the number removed. Repeat with the image set enlarged by the critical values. When all marks are rational, move the finite ones into $[0,1]$ by an affine map taking their extrema to the endpoints, with a singleton sent to zero. For an interior point $a/(a+b)$, with positive integers $a,b$, postcompose with a multiple of $T^a(1-T)^b$ scaled to have maximum one on this interval. The endpoints merge, the selected value maps to one and there are no new branch values outside $\{0,1,\infty\}$. Repeat until no interior point remains.

If $\deg\phi=d$, the reduced inverse image $M'$ of the three points has degree $d+2-2g_C$ by Riemann--Hurwitz. Ordinary $abc$ applied to $\phi(P)$, permuting the three marks to put the fraction in $(0,1)$, gives $d\tau\le N_{M'}(P)+o(\tau)$. Here $h(\phi(P))=d\tau+o(\tau)$ by \eqref{eq:height}, and away from finitely many primes reduction into $M'$ is equivalent to reduction of the image into the three marks. The additional points contribute at most $(\deg M'-\deg M)\tau+o(\tau)$. This proves \eqref{eq:curveabc}.

\subsection*{The point above the diagonal}
Since $b/z\to0$, compactness gives a subsequence converging in $C(\R)$ to a point $q$ above $[1:1:1]$. Its Galois orbit is a reduced rational divisor $Q$ of degree $s$. All three sections are nonzero there. Write
\[
       m=\ord_q(F_1/F_3-1),\qquad n=\ord_q(F_2/F_3-1).
\]
These positive orders are finite, since no two coordinates agree identically, and are the same at all conjugates. Let $\ell(P)=\lambda_{Q,\infty}(P)$ be the archimedean local height, equal near $q$ to minus the logarithm of the absolute value of a uniformizer up to $O(1)$. The two ratios differ from one in absolute value by quantities comparable to $b/z,h/z$. Hence
\begin{equation}\label{eq:distance}
                  H-B=m\ell(P)+O(1),\qquad H-E=n\ell(P)+O(1).
\end{equation}
It follows that $m\le n$. Passing to another subsequence, set $R=\lim\ell(P)/\tau$. The first inequality of \eqref{eq:off} gives $R>0$, and \eqref{eq:height} gives $R\le s$.

Let $M_0$ be the reduced union of the zeros of the three coordinate sections. It is disjoint from $Q$. The nonarchimedean part of $h_Q$ gives $N_Q(P)\le s\tau-\ell(P)+o(\tau)$. Applying \eqref{eq:curveabc} to $M_0+Q$ yields
\begin{equation}\label{eq:budget}
  -o(\tau)\le(\deg M_0)\tau-N_{M_0}(P)
                     \le (2-2g_C-R)\tau+o(\tau).
\end{equation}
In particular $g_C=0$ and $R\le2$. Since $C$ has a rational point it is isomorphic over $\Q$ to $\PP^1$. Divisors of equal degree are now linearly equivalent. Using $\mathcal O_C(DQ)\simeq\cL^{\otimes s}$ improves the upper bound on the local height to
\begin{equation}\label{eq:sharpheight}
                            \ell(P)\le s\tau+O(1).
\end{equation}
The bounded error will be needed at equality in the mixed estimate.

\section{Wronskians and multiplicities}\label{sec:wr}

In a local frame of $\cL$ use the roots $u_i=F_i^{1/r}$. At a zero these can be expanded in fractional powers of a local parameter. With derivatives taken in that parameter write $[u,v]=uv'-vu'$ and let $\mu_r$ be the group of $r$th roots of unity. We use two differentials,
\begin{align}
 \cW_1 &=\prod_{\xi,\zeta\in\mu_r}[\xi u_1-u_3,\zeta u_2-u_3],
                                      \label{eq:brackets}\\
 \cW_2 &=\det\begin{pmatrix}
        u_1&u_2&u_3\\ u_1'&u_2'&u_3'\\ u_1''&u_2''&u_3''
        \end{pmatrix}^{\!r}.          \label{eq:det}
\end{align}
The first is sensitive to contact with the diagonal. The second distinguishes a zero of order exactly $r$ from one of order just above $r$.

\begin{lem}\label{lem:orders}
The two expressions are single-valued meromorphic sections, respectively, of
\[
           \cL^{\otimes 2r}\otimes K_C^{\otimes r^2},
           \qquad \cL^{\otimes 3}\otimes K_C^{\otimes 3r}.
\]
If the three root germs at $q$ are linearly independent over $\C$, both sections are nonzero and at each point of $Q$ they have orders at least
\begin{align}
       \ord\cW_1&\ge\max\{Lm-r^2+1,\ (L-r)m+rn-r^2\},\label{eq:ord1}\\
       \ord\cW_2&\ge\max\{2r(m-1),\ r(m+n)-3r\}.\label{eq:ord2}
\end{align}
\end{lem}

\begin{proof}
Changing the first or second root by an element of $\mu_r$ permutes the brackets. A change $u_3\mapsto\omega u_3$ permutes them after extracting a common factor $\omega^2$ from each, with total factor one. The determinant power is invariant as well. Multiplying every column function in a Wronskian of size $k$ by a common unit multiplies the Wronskian by its $k$th power. A change of parameter contributes the Jacobian to power $k(k-1)/2$. Both statements follow by triangular row operations and give the asserted bundles. Invariance under changes of local roots also removes all fractional powers from the two sections.

Independent analytic germs admit a basis with distinct initial orders. The Wronskian in that basis has a nonzero leading coefficient by the Vandermonde determinant. This proves nonvanishing, including that of every bracket.

Use the frame $F_3$ and roots equal to one at the mark under consideration. Thus $u_3=1$, and $u_1-1,u_2-1$ have orders $m,n$. The contributions to the order in \eqref{eq:brackets} are
\[
\begin{array}{ccc}
\toprule
  \text{Root choices}&\text{Number of brackets}&\text{Order per bracket at least}\\
\midrule
  \xi=\zeta=1& 1 & m+n-1\\
  \xi\ne1,\ \zeta=1&r-1& n-1\\
  \zeta\ne1&r(r-1)&m-1\\
\bottomrule
\end{array}
\]
When $m=n$ the first order improves to $2m$ by cancelling the initial terms in one column. Otherwise $n\ge m+1$. Adding the orders gives \eqref{eq:ord1}. In \eqref{eq:det} subtract the last column from each of the first two. Expansion along the constant column gives order at least $m+n-3$, or $2m-2$ if $m=n$ by the same cancellation. Taking the $r$th power gives \eqref{eq:ord2}.
\end{proof}

\subsection*{Poles at the coordinate zeros}
At a point of $M_0$ sort the vanishing orders of the sections as $(0,i,j)$, using the absence of common zeros. Put $c_1=r^2$ and $c_2=3r$. For $\alpha=1,2$ define coefficients
\begin{align*}
 b_1(i,j)&=w_1(i,j),\\
 b_2(i,j)&=\begin{cases}
        (2r-2i)_+ &0<i=j,\\
        \max\{\omega(i)+d(j),\ \omega(j)+d(i)\}&\text{otherwise},
             \end{cases}
\end{align*}
where $v_+=\max(v,0)$. Denote the effective divisor with these coefficients on $M_0$ by $\cB_\alpha$. It is rational since all orders are Galois invariant. This definition makes sense even if the corresponding Wronskian vanishes identically.

\begin{lem}\label{lem:poles}
For a nonzero $\cW_\alpha$ its pole divisor is bounded by $\cB_\alpha$. Moreover $0\le b_\alpha(i,j)\le c_\alpha$, and for every integer $e\ge1$,
\begin{equation}\label{eq:transport}
          e\,b_\alpha(i,j)\le c_\alpha(e-1)+w_\alpha(ei,ej).
\end{equation}
\end{lem}
\begin{proof}
For $\alpha=1$, each term of a bracket has only one derivative. This costs at most $\max(d(i),d(j))/r$ in pole order. There are $r^2$ brackets. The inequality $e\,d(i)\le r(e-1)+d(ei)$ gives \eqref{eq:transport}.

For $\alpha=2$ the first and second derivatives occur in different columns. At a column of order $i/r$ they have pole orders bounded by $d(i)/r$ and $\omega(i)/r$ respectively, also when $i=0$ or $r$. For $0<i=j$ cancel the initial terms of one root against the other. Their orders are now at least $i/r$ and $i/r+1$. Three differentiations in total give order at least $2i/r-2$ for the determinant. These facts prove the pole estimates. The coefficients $b_2$ are bounded by both $3r$ and $\omega(i)+\omega(j)$, which proves \eqref{eq:transport} for $e=1$.

For $e\ge2$ a term bounded by $2r-u$ with $u>0$ is controlled by
\[
          e(2r-u)-3r(e-1)\le r-eu\le d(eu).
\]
Use this also for the equal-order case with $u=i$. The only other positive terms to consider are $3r-i-j$ with $i,j$ distinct and positive. Their contribution after multiplication by $e$ and subtraction of $3r(e-1)$ is $3r-ei-ej$. For distinct positive $v,w$ we have
\[
                       3r-v-w\le\omega(v)+\omega(w).
\]
If one equals $r$, use the other. Otherwise $\omega(v)\ge2r-v$ and $\omega(w)\ge2r-w$. All contributions after subtraction are at most $3r$, as needed for the cap in $w_2$.
\end{proof}

\begin{lem}\label{lem:charge}
On the sequence of Section~\ref{sec:curve}, for each $\alpha=1,2$,
\begin{equation}\label{eq:charge}
               (\deg\cB_\alpha)\tau
           \le \log U_\alpha+c_\alpha(2-R)\tau+o(\tau).
\end{equation}
\end{lem}
\begin{proof}
At a good prime where $P$ meets $M_0$ with multiplicity $e$, the sorted valuations of the primitive coordinates are $(0,ei,ej)$. Indeed we may exclude finitely many primes so that the geometric marks stay disjoint and the sections have the same vanishing orders on the model. In a local frame each is a unit times the relevant power of a local equation of the mark. At least one is a unit. One can check this after an unramified splitting extension.

Consider the effective divisor $c_\alpha M_0-\cB_\alpha$. Its nontruncated count includes at this prime the multiplicity $e(c_\alpha-b_\alpha(i,j))$, which is at least $c_\alpha-w_\alpha(ei,ej)$ by \eqref{eq:transport}. Comparing with its height yields
\[
      c_\alpha N_{M_0}(P)-\log U_\alpha
           \le(c_\alpha\deg M_0-\deg\cB_\alpha)\tau+o(\tau).
\]
Weights at omitted primes are nonnegative, so they cause no difficulty. Rearranging and applying \eqref{eq:budget} gives \eqref{eq:charge}.
\end{proof}

\section{Proof of the general bounds}\label{sec:complete}
\begin{proof}[Proof of Proposition~\ref{prop:primitive}]
Suppose one of the assertions fails. Lemmas~\ref{lem:curve} and \ref{lem:failures} put a subsequence on a fixed curve with the notation of Section~\ref{sec:curve}. Take $\alpha=1$ for \eqref{eq:fail1} and \eqref{eq:fail2}, and $\alpha=2$ for \eqref{eq:fail3}. We can pass to a further subsequence such that $T_*=\lim(\log U_\alpha)/\tau$ exists and is finite, by the respective failure inequalities. Write $W=(L-r)m+rn$. From \eqref{eq:distance} and $\log x=H+o(1)$ we get, respectively,
\begin{align}
        LmR&\ge (2r-\mu)D+T_*,\label{eq:contr1}\\
         WR&\ge 2rD+(1+\theta)T_*,\label{eq:contr2}\\
     r(m+n)R&\ge3D+T_*+\eps D.\label{eq:contr3}
\end{align}

\newpage
\paragraph{Dependent root germs.}
Assume first that the germs of the three roots are linearly dependent. Choose the real germs taking the value one at $q$ in the frame $F_3$. The relation may be taken real and all its coefficients must be nonzero, since a two-term relation would make two coordinates identical. Thus after constant real rescalings the image curve is parametrized by
\begin{equation}\label{eq:dependent}
                  [u:v]\longmapsto [u^r:v^r:(u+v)^r].
\end{equation}
Indeed the analytic branch lies on this closed irreducible curve and is nonconstant. The parametrization is birational. For generic $t=u/v$, another parameter with the same image would be $\xi t$ with $\xi t+1=\zeta(t+1)$ for $\xi,\zeta\in\mu_r$, forcing $\xi=\zeta=1$ outside finitely many $t$. Consequently $D=r$.

The parameter at the mark is real, say $t_0$, with $t_0(t_0+1)\ne0$. Every quotient of distinct coordinates in \eqref{eq:dependent} has nonzero derivative there, giving $m=n=1$. Any other preimage of the same plane point would satisfy
\[
             |t|=|t_0|,\qquad |t+1|=|t_0+1|.
\]
Subtracting squares forces $\Re(t)=t_0$, whence $t=t_0$. The mark above the original rational point $[1:1:1]$ is therefore unique and rational. In particular $R\le s=1$. Since $L<(2r-\mu)r$ and $2r<3r$, all three displayed failure inequalities are impossible.

\paragraph{Independent root germs.}
Adding $\cB_\alpha$ to the divisor of $\cW_\alpha$ gives an effective divisor by Lemma~\ref{lem:poles}. Its support at $Q$ is unaffected. As $\deg K_C=-2$, the total degrees from Lemma~\ref{lem:orders} are
\[
            2rD-2r^2+\deg\cB_1,\qquad 3D-6r+\deg\cB_2.
\]
Each is at least $s$ times the corresponding lower bound in \eqref{eq:ord1} or \eqref{eq:ord2}. These bounds are nonnegative. Using $s\ge R$ and Lemma~\ref{lem:charge} gives
\begin{align}
            (Lm+1)R&\le2rD+T_* &&(\alpha=1),\label{eq:finish1}\\
        WR+(s-R)(W-r^2)&\le2rD+T_* &&(\alpha=1),\label{eq:finish2}\\
              r(m+n)R&\le3D+T_* &&(\alpha=2).\label{eq:finish3}
\end{align}
In \eqref{eq:finish2} we kept the full contribution $s(W-r^2)$. For \eqref{eq:finish3} the term $r(m+n)-3r$ may be negative, but the maximum in \eqref{eq:ord2} is nonnegative. This excludes \eqref{eq:contr3} since $\eps D>0$.

\paragraph{The gain in the span exponent.}
Equations \eqref{eq:contr1} and \eqref{eq:finish1} give $0<R\le\mu D$, impossible for $r\ge3$. If $r=2$, Lemma~\ref{lem:failures} gives $D\le2D_0$, so $R\le1/4$. On the other hand $m\le D$, since $F_1-F_3$ is a nonzero section of degree $D$. By \eqref{eq:contr1} we have $R\ge(4-\mu)/5\ge31/40$, a contradiction.

\paragraph{Equality in the mixed estimate.}
Combining \eqref{eq:finish2} with \eqref{eq:contr2} gives
\[
                 \theta T_*+(s-R)(W-r^2)\le0 .
\]
As $W\ge L=r^2+1$, this forces $T_*=0$, $R=s$ and $Ws=2rD$. We now return to the estimates with bounded error. Equations \eqref{eq:distance} and \eqref{eq:sharpheight} give
\[
      \log\frac{b^{L-r}h^r}{x^A}
           =2rH-W\ell(P)+O(1)
           \ge(2rD-Ws)\tau-O(1)=-O(1).
\]
Since $U_1\ge1$, this contradicts \eqref{eq:fail2}. This proves the proposition.
\end{proof}

\newpage
\section{Polynomials with two coefficient gaps}\label{sec:gaps}

We turn to the sharper estimate for one small gap. The following polynomial classification is independent of any arithmetic hypothesis. Including the endpoint $e=2M/5$ is essential for a strict gain in the exponent.

\begin{lem}\label{lem:poly}
Let $M\ge1$ and $0\le e\le2M/5$ be integers. Suppose all complex roots of
\begin{equation}\label{eq:lac}
                  F(Z)=1+Z^{2M}+\sum_{i=M-e}^{M+e} a_i Z^i
\end{equation}
have multiplicity at least two. Then one of the following holds.
\begin{enumerate}
\item $F=(1+cZ^{2M/j})^j$ for $j=2$ or $3$, where $j\mid2M$ and $c^j=1$.
\item $M=5k$, $e=2k$ for an integer $k\ge1$, and
\begin{equation}\label{eq:border}
       F=(1+3T+3T^2)^2(1-2T+3T^2)^3,\qquad
       T=cZ^k,\qquad 243c^{10}=1 .
\end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
Write $F=P^2Q^3$ with $P,Q$ monic and $Q$ squarefree, using one factor of $Q$ for each root of odd multiplicity. The polynomials $P,Q$ may share roots. Put
\[
 q_0=\deg Q,\qquad S=PQ,\qquad s_0=\deg S=M-q_0/2,\qquad w=M-e.
\]
The expression
\[
                  V_0=\frac{ZS F'}{2M F}
\]
is a polynomial of degree $s_0$, since $S$ contains every distinct root and $ZF'/(2MF)$ tends to one at infinity. By the two gaps in \eqref{eq:lac}, $Z^w$ divides $V_0$, and $ZF'/(2MF)=1+O(Z^{-w})$ at infinity. Thus
\[
      U=S-V_0,\qquad V=Z^{-w}V_0,\qquad
      \deg U\le\deg V=s_0-w=e-q_0/2 .
\]
Both are nonzero, and $U(0)=S(0)\ne0$.

\paragraph{Two divisibilities.}
For $j=2,3$ put
\begin{equation}\label{eq:wj}
                  W_j=Z(U'V-UV')+(2M/j-w)UV .
\end{equation}
We claim that $P\mid W_2$ and $Q\mid W_3$. At a simple root $\alpha$ of $S$ the multiplicity in $F$ is $j=2$ or $3$ according as $\alpha$ belongs to $P$ or $Q$. The residue of $F'/F$ gives
\[
                    \alpha S'(\alpha)=(2M/j)V_0(\alpha).
\]
Substitute $S=U+Z^wV$, use $U(\alpha)=-\alpha^wV(\alpha)$, and multiply by $V(\alpha)$ to obtain $W_j(\alpha)=0$. If $\alpha$ is a root of $S$ of multiplicity $l\ge2$, both $U$ and $V$ vanish to order at least $l-1$. The bracket of two functions with a common factor is divisible by the square of that factor. Thus both $W_j$ vanish to order at least $2l-2\ge l$, proving the claim also at shared roots.

If $W_j$ is identically zero, the logarithmic derivative of $V_0/U$ is $2M/(jZ)$. Hence $2M/j$ is integral and $V_0/U=cZ^{2M/j}$. Inserting this into $ZF'/(2MF)=V_0/(U+V_0)$ and comparing logarithmic derivatives gives $F=(1+cZ^{2M/j})^j$ by $F(0)=1$. Monicity gives $c^j=1$.

\paragraph{Equality in both degrees.}
Suppose both $W_j$ are nonzero. Their degrees are at most $2e-q_0$, so the divisibilities imply
\[
                  M-3q_0/2\le2e-q_0,\qquad q_0\le2e-q_0.
\]
Thus $2M-4e\le q_0\le e$. Since $e\le2M/5$, necessarily $M=5k$, $e=q_0=2k$, $w=3k$ and $\deg P=\deg Q=2k$. Both divisibilities are equalities up to constants. In particular $\deg U=\deg V=k$ and $V(0)\ne0$, by the leading and constant terms in \eqref{eq:wj}.

Normalize $P,Q,U,V$ by their constant terms to obtain $p,q,u,v$, respectively. Then
\begin{align}
 p&=uv+\frac{Z}{2k}(u'v-uv'),&
 q&=uv+\frac{3Z}{k}(u'v-uv'),\label{eq:pq}\\
 pq&\equiv u\pmod {Z^{3k}},&
 p^2q^3&\equiv1\pmod {Z^{3k}}.\label{eq:mod}
\end{align}
The normalizing factors in \eqref{eq:pq} come from $2M/2-w=2k$ and $2M/3-w=k/3$. The congruences follow from $S=U+Z^{3k}V$ and \eqref{eq:lac}.

Let $i$ be the least positive index with $a=[Z^i]u$ or $b=[Z^i]v$ nonzero. Then $i\le k$ and \eqref{eq:pq} has no earlier positive coefficients. By \eqref{eq:mod}, $p_i+q_i=a$ and $2p_i+3q_i=0$, where $p_i,q_i$ are the respective coefficients. Thus $p_i=3a$ and $q_i=-2a$. With $d=i/k$, \eqref{eq:pq} now reads
\[
       \begin{pmatrix}d-4&2-d\\3+3d&1-3d\end{pmatrix}
       \binom{a}{b}=0 .
\]
The determinant is $10(d-1)$. Therefore $i=k$ and $b=3a$. In particular $u=1+cZ^k$ and $v=1+3cZ^k$ for some $c\ne0$. Substitution in \eqref{eq:pq} gives precisely the two factors in \eqref{eq:border}. Finally $F=p^2q^3$ and its leading coefficient is $243c^{10}=1$.
\end{proof}

\begin{rem}
The second case is genuine over $\C$. The expansion in the variable $T$ is
\begin{equation}\label{eq:expansion}
             1+10T^3+15T^4-12T^5+45T^6+90T^7+243T^{10}.
\end{equation}
The coefficients of $T^3$ and $T^7$ will rule out this case on the rational marked curve.
\end{rem}

\section{The cubic exception}\label{sec:small}
\begin{proof}[Proof of Theorem~\ref{th:small}]
Take $\delta=1/(40D_0)$ as in \eqref{eq:gain}. If the assertion fails there is a sequence of powerful triples with $x\to\infty$,
\begin{equation}\label{eq:tiny}
                    h\le x^\delta,\qquad b\le x^{2/5+\delta},
\end{equation}
for which the asserted second alternative fails. Fix the position of the closest pair by passing to a subsequence. Write $a,a+h$ for its members and $v$ for the remaining integer.

\paragraph{The degree bound and the divisor of the small difference.}
Apply Lemma~\ref{lem:curve} \emph{before} dividing by $g$. Here $r=2$, $D_2(xyz)=1$, and
\[
           2(\log b+\log h)\le(4/5+4\delta)\log x
                                      \le(9/10)\log z .
\]
Thus we can take $\xi=1/12$ and $\rho=1/100$. Pass to a fixed component of degree $D\le2D_0$. Now divide by $g\le h$ and write primes on the resulting variables. We have $x'\ge x^{1-\delta}$, and
\[
        h'\le (x')^\delta,\qquad b'\le(x')^{2/5+\delta},\qquad
        \log g\le\frac{\delta}{1-\delta}\log x' .
\]
Indeed $(x^\alpha/g)\le (x/g)^\alpha$ for $\alpha\le1$, and $g\le x^\delta$. The projective points are unchanged. Use Section~\ref{sec:curve} with $H=\log z'$, $B=\log b'$, $E=\log h'$.

By \eqref{eq:distance} we have $nR\ge(1-\delta)D$. The section representing the smaller difference vanishes to order $n$ at each point of $Q$. Therefore
\[
                D-\tfrac1{20}\le (1-\delta)D\le nR\le ns\le D .
\]
The outer bounds use $\delta D\le1/20$. Since $ns$ is an integer, $ns=D$ and the full zero divisor of that section is $nQ$. In particular $R\ge(1-\delta)s$. The bound $R\le2$ forces $s=1$ or $2$.

\paragraph{The closest pair.}
On $C$ form the rational functions whose values on the sequence are
\[
                         f=a/h,\qquad f+1=(a+h)/h,\qquad G=v/h .
\]
These are ratios of the corresponding sections to the difference section, defined over $\Q$. They have poles of order $n$ precisely on $Q$. Their zeros are the zeros of the numerator sections, disjoint from $Q$. As in the proof of Theorem~\ref{th:orders}, $U_1(x',y',z')\le g$. By Lemma~\ref{lem:charge},
\[
    \deg\cB_1\le4(2-R)+\frac{D\delta}{1-\delta}
    \le4(2-s)+8\delta+\frac{D\delta}{1-\delta}<4(2-s)+1 .
\]
Since the degree is integral, $\deg\cB_1\le4(2-s)$. Each point where any of the three sections has a simple zero contributes two to that degree. Thus at most $2(2-s)$ geometric points in their union can be simple zeros of any section.

Let $a_0$ be the total number of distinct zeros of $f$ and $f+1$. These two sets are disjoint, and both functions have degree $D$. The ramification of $f$ above infinity is $D-s$. Counting the ramification over $0,-1,\infty$ and applying Riemann--Hurwitz on the genus-zero curve gives
\[
               (2D-a_0)+(D-s)\le2D-2,\qquad a_0\ge D+2-s .
\]
On the other hand, all but at most $2(2-s)$ of these zeros have multiplicity at least two, so $2D\ge2a_0-2(2-s)$. Equality follows throughout. All zeros of the pair have orders one or two and the pair accounts for all $2(2-s)$ available simple zeros. In particular every simple zero of $G$ occurs at a simple zero of the pair.

\paragraph{Two poles.}
Work over $\C$. If $s=2$, the divisor of $f(f+1)$ is even and the function is a square on the rational curve. If $s=1$, pass to the smooth double cover obtained by adjoining $\sqrt{f(f+1)}$. It is ramified at exactly the two simple zeros just found. It therefore has genus zero, and the one pole of $f$ splits into two unramified points. Every possible simple zero of $G$ becomes a double zero on this cover.

In either case we now have a rational curve with two poles of $f$, each of order $M=n$, and all zeros of $G$ of multiplicity at least two. The function
\[
                       V=2f+1+2\sqrt{f(f+1)}
\]
has inverse given by changing the sign of the root. Thus it is a unit off the two poles and $V+V^{-1}=4f+2$. It follows that it has one zero and one pole, both of order $M$. Choose a coordinate $Z$ with $V=Z^M$, so that
\begin{equation}\label{eq:laurent}
                         4f+2=Z^M+Z^{-M}.
\end{equation}
At both poles $G-f$ has pole order at most $e=n-m$. Indeed the numerator difference is, up to sign, $F_1-F_3$ or $F_1-F_2$, and has order at least $m$ throughout $Q$. Any cover used is unramified there. By \eqref{eq:distance} and $nR\le D$,
\[
                       \frac eM=1-\frac mn
                             \le 1-\frac{mR}{D}=\lim\frac{\log b'}{H}\le\frac25+\delta .
\]
If $e/M>2/5$ then $5e-2M\ge1$ and $e/M-2/5\ge1/(5M)\ge1/(10D_0)>\delta$. Thus $e/M\le2/5$. By \eqref{eq:laurent}, $4Z^M G=1+Z^{2M}+Z^M(4G-4f-2)$ is of the form \eqref{eq:lac}. Its constant term is one and every root has multiplicity at least two. Apply Lemma~\ref{lem:poly}.

\paragraph{Excluding the endpoint over $\Q$.}
In case \eqref{eq:border}, consider the following function on the \emph{original} curve $C$, defined over $\Q$,
\[
                         \Phi=\frac{(4G-4f-2)^5}{(4f+2)^2}.
\]
The two poles on the new curve map onto the support of $Q$. At $Z=0$ the leading term of $4G-4f-2$ is $10c^3 Z^{-2k}$, and at $Z=\infty$ it is $90c^7 Z^{2k}$, by \eqref{eq:expansion} and $M=5k$. Thus the pullback of $\Phi$ is regular there, with respective values
\[
                     (10c^3)^5,\qquad (90c^7)^5 .
\]
Their ratio is $(90c^7)^5/(10c^3)^5=9^5c^{20}=1$. Their common value $\beta$ satisfies
\[
                           \beta^2=10^{10}/3^{15}.
\]
It is irrational, by the odd valuation at three. But $\Phi$ is rational over $\Q$ and has that same value at every point of the single Galois orbit $Q$. Its value must be fixed by Galois and hence rational. This excludes the endpoint case. The choice of the coordinate $Z$ did not need to be rational over $\Q$.

\paragraph{The two powers.}
For $j=2$ the formula of Lemma~\ref{lem:poly} gives $4G=Z^M+Z^{-M}+2c$ with $c=\pm1$, hence $G=f$ or $G=f+1$, both impossible. For $j=3$ we have $3\mid M$. Set
\[
          u=c(Z^{-M/3}+cZ^{M/3}),\qquad c^3=1 .
\]
Expanding gives $u^3=4G$ and $3u=4G-4f-2$. Eliminating $u$ yields an identity on $C$ itself. At each point of the sequence this gives
\[
                      (4v-4a-2h)^3=108vh^2 .
\]
In particular $v>a+h/2$, so the remaining number must be $z$, with $x=a$ and $y=a+h$. The identity becomes \eqref{eq:sharp}. If $h$ is odd, $2b-h$ is odd and \eqref{eq:sharp} gives $v_2(z)=1$, contradicting powerfulness. Finally put $t=(2b-h)/(3h)$. Then $z=2ht^3$, $b=(3t+1)h/2$ and $x=(h/2)(t-1)(2t+1)^2>0$. This proves \eqref{eq:param} with $t>1$, contradicting the choice of counterexamples.
\end{proof}

\paragraph{Which parameters occur for $h=2$?}
In \eqref{eq:param}, integrality of $4t^3$ forces a rational $t$ to be an integer when $h=2$. For any integer $t\ge2$ the three displayed integers are powerful exactly when every prime dividing either $t-1$ or $t+1$ to order one is $3$. Indeed $\gcd(t-1,2t+1)$ and $\gcd(t+1,2t-1)$ both divide $3$, and a factor $3$ in $t\mp1$ also divides $2t\pm1$. This describes the allowed parameters without requiring the Pell construction to exhaust them.

\appendix
\section{Simple prime factors}\label{app:v1}
The first version \cite{v1} concerned the product $S(N)=\prod_{v_p(N)=1}p$ of the primes occurring exactly once in an integer $N$. This differs from $T(N)$ in Theorem~\ref{th:main}. The following two statements explain separately the role of the shift size and of the exponent on the product.

\begin{cor}\label{cor:simple}
Assume \eqref{eq:joint}. For some $\eta>0$ and all positive integers $x<y<z$ with $x$ sufficiently large,
\[
             b^5\big(S(x)S(y)S(z)\big)^2>x^{1+\eta} g^2,\qquad
             b^9 h^2 S(xyz)^2>x^{1+\eta} g^8 .
\]
In particular $b\le x^{1/22}$ implies $S(xyz)>x^{1/4}$ for sufficiently large $x$.
\end{cor}
\begin{proof}
Take $r=2$ in \eqref{eq:primitive1}, with exponent gain $\nu=\nu_2$. Divide by $g$ as before and write
\[
            I=\gcd(x',y')\gcd(x',z')\gcd(y',z')
                  \le\frac{bh(b-h)}{g^3}\le\frac{b^2h}{g^3}.
\]
At every prime not dividing $g$, a simple factor of a primitive entry is a simple factor of the corresponding original entry. Outside $gI$ it is also a simple factor of $xyz$. Hence the primitive $U_1$ is at most each of
\[
                      g^2(S(x)S(y)S(z))^2,\qquad (gI)^2 S(xyz)^2 .
\]
If $g\le x^{1/2}$, \eqref{eq:primitive1} applies to $x'\ge x^{1/2}$ and gives the two claims with $x^{1+\eta}$ replaced by $x^{1+\nu}g^{-\nu}$. Take $\eta=\nu/2$. If $g>x^{1/2}$, both follow directly from $b,h\ge g$. Finally $b^9h^2\le b^{11}\le x^{1/2}$ under the asserted span restriction.
\end{proof}

\begin{prop}\label{prop:moving}
For every $0<\eps<1$ there is a $c_\eps>0$ such that for all integers $x\ge2$, $0<a<b\le x^{c_\eps}$ and $N=x(x+a)(x+b)$,
\[
                      S(N)\ge x^{1-\eps},\qquad N/S(N)\le x^{2+\eps}.
\]
Either \eqref{eq:joint} or the moving binary forms estimate \cite[Theorem B]{abc} for split quartics over $\Q$ suffices.
\end{prop}
\begin{proof}
It suffices for each $0<\gamma<1/2$ to have a $K_\gamma\ge1$ such that, uniformly for all integer shifts $0<a<b$,
\begin{equation}\label{eq:moving}
                   \log\rad N\ge(2-\gamma)\log x-K_\gamma\log b .
\end{equation}
Indeed $(\rad N)^2\le NS(N)$ and $x^3\le N\le x^3 b^2$ yield
\[
                N/S(N)\le (N/\rad N)^2\le x^{2+2\gamma}b^{4+2K_\gamma}.
\]
Take $\gamma=\eps/4$ and $c_\eps=\eps/(8+4K_\gamma)$.

\paragraph{From the joint radical inequality.}
Take the fractions $x/(x+a),x/(x+b)$ reduced to lowest terms. As in Lemma~\ref{lem:curve}, the two gcds cancel in the required direction. Using that the unreduced denominators are at least $x$, off the exceptional equation we get
\[
          (2-2\rho)\log x\le\log\rad N+2\log b+O_\rho(1).
\]
Fix $0<2\rho<\gamma$. For the exceptional points put $t=x/b$, $s=a/b$. Substituting $t/(t+s),t/(t+1)$ in $\Psi$ and clearing denominators gives a nonzero polynomial $R(T,S)\in\Z[T,S]$ because the substitution is birational.

If $R(T,s)$ is nonzero, clearing denominators gives integral coefficients of size $O_R(b^{\deg_S R})$. After removing any initial power of $T$, the rational root theorem bounds the logarithmic height of $t$ by $O_R(\log b)$. Since $\log x\le h(t)+\log b$, this suffices. Only finitely many rational $s$ make $R(T,s)$ identically zero. For each, apply \eqref{eq:curveabc} on $\PP^1$ with marks $0,-s,-1,\infty$. After absorbing the finitely many points of bounded height it gives
\[
          (2-\gamma)h(t)\le\log\rad N+\log b+O_{s,\gamma}(1),
\]
since outside primes dividing $b$ a marked reduction requires a prime of $N$. This proves \eqref{eq:moving}, as $\log b\ge\log2$.

\paragraph{From moving quartics.}
The primitive binary quartic $F(X,Y)=XY(X+aY)(X+bY)$ has four distinct projective roots and maximum coefficient at most $b^2$. At $(x:1)$ the truncated count is exactly $\log\rad N$. The estimate of \cite[Theorem B]{abc} gives
\[
                (2-\gamma)\log x\le\log\rad N+C_{1,4,\gamma}(1+2\log b).
\]
This proves \eqref{eq:moving} directly. For the precise estimate in \cite{v1}, it suffices to use $\gamma=1/4$ alone. Indeed $S(N)\ge(\rad N)^2/N\ge x^{1/2}b^{-2K_{1/4}-2}$, giving $S(N)\ge x^{1/4}$ when $b\le x^{1/(8K_{1/4}+8)}$.
\end{proof}

\newpage
\section{An unconditional polynomial bound}\label{app:poly}

A nonzero polynomial is called $r$-full if every complex zero has multiplicity at least $r$. The argument of Section~\ref{sec:wr} gives a geometric analogue without \eqref{eq:joint}.

\begin{cor}\label{cor:poly}
Let $A_1,A_2,A_3\in\C[T]$ be distinct monic $r$-full polynomials of the same positive degree $d_0$. Set $e=\max_{i<j}\deg(A_i-A_j)$ and $c=\deg\gcd(A_1,A_2,A_3)$. Then
\[
     e\ge\min\left\{\frac{(r-1)d_0+c}{r},\
              \frac{(r-1)^2d_0+rc}{r^2+1}+1\right\}.
\]
If no zero in any of the three polynomials has multiplicity strictly between $r$ and $2r$, then also
\[
     e\ge\min\left\{\frac{(r-1)d_0+c}{r},\
                      \left(1-\frac3{2r}\right)d_0+2\right\}.
\]
\end{cor}
\begin{proof}
Cancel the common factor and homogenize on $\PP^1$. The pullback degree is $D=d_0-c$ and the minimum contact order at infinity is $m=d_0-e$. Permute the three sections so that the first difference has order $m$ there and the second has order at least $m$. In the dependent case the map to the normalization of the curve \eqref{eq:dependent} has degree $D/r$. Every coordinate ratio on that normalization has nonzero derivative at the chosen branch. Thus $m\le D/r$, giving the first entry in both minima. This argument needs no uniqueness of the branch over $\C$.

For independent germs, removing a common zero of order $v$ gives $b_1(i,j)\le rv$ since the original positive orders were all at least $r$. Elsewhere $b_1=0$. Hence $\deg\cB_1\le rc$. The order of $\cW_1$ at infinity then gives
\[
                   Lm-r^2+1\le 2r(d_0-c)-2r^2+rc .
\]
Under the further restriction, $b_2=0$ away from removed zeros. At a removed zero, $v\ge r$ gives $b_2\le3v$. The second section yields
\[
                    2r(m-1)\le3(d_0-c)-6r+3c.
\]
Rearranging proves the remaining bounds.
\end{proof}

\section{A degree for the exceptional equation}\label{app:degree}

For clarity we give the degree specialization behind \eqref{eq:gain}. The qualitative formulation \eqref{eq:joint} alone gives some $D_0$. To prescribe one, use the stronger statement \texttt{uniformFormsBound} in \cite{joint}, with the degree function of \cite{degree}. We record the dependence because it is suppressed in the final statement of \texttt{jointRadicalBound}.

\begin{prop}\label{prop:degree}
In \eqref{eq:gain} one admissible choice from \cite{joint,degree} is
\[
                  D_0=\text{\texttt{JetCount.exceptionalDegree}}(3,4,900000).
\]
\end{prop}

\begin{proof}
Write $z_i=a_i/c_i$ for the reduced fractions of \eqref{eq:joint}, and consider the five entries
\[
             \mathbf a=(1,z_1,1-z_1,z_2,1-z_2),\qquad H_0=h(\mathbf a).
\]
There are four frames $(1,t_1,t_2)$ with $t_i=z_i$ or $1-z_i$. Each is carried to $(1,z_1,z_2)$ by an integral unimodular transformation. At each place $w$ of $\Q$ choose the member of each pair with smaller absolute value. With $M_w=\max_{u\in\mathbf a}|u|_w$ denoting the maximum over the five entries of $\mathbf a$, the sum of the three local terms $\log M_w-\log|t|_w$ for this frame, summed over the places, equals
\[
                    3H_0+\sum_{i=1}^2 h((1-z_i)/z_i).
\]
This uses $\min(u,v)\max(u,v)=uv$ for positive $u,v$ and the product formula. The radical term is the logarithm of the radical in \eqref{eq:joint}, since the vector contains one.

Take the parameter $E_0=900000$. With frame size three, four frames and five entries the coefficient of $H_0$ on the right of the linear forms estimate is
\[
                 3+100\cdot 3^2\cdot5/E_0=3+1/200.
\]
Thus off a nonzero homogeneous polynomial of degree $D_0$ evaluated at $(1,z_1,z_2)$ we obtain
\[
       \sum_i h((1-z_i)/z_i)
          \le H_0/200+\log\rad\!\left(\prod_i a_i(c_i-a_i)c_i\right)+O(1).
\]
The field is fixed. Write $H_1=\sum_i h(z_i)=\log(c_1c_2)$. We have $H_0\le2H_1+2\log2$ and $\sum_i h((1-z_i)/z_i)\ge H_1-2\log2$ by the elementary height inequalities. Hence \eqref{eq:joint} holds at $\rho=1/100$. Dehomogenizing at the first coordinate preserves nonvanishing as a polynomial and cannot increase its total degree.
\end{proof}

For an integer-only description of the same bound, put $E_0=900000$ and set
\begin{align*}
   c_0 &= 2(2\cdot3^5)^3+1,&
   t_0 &= 4\big(3(E_0+1)^3+1\big),\\
   l_0 &= 3(E_0+1)(10E_0+2)+1,&
   Q_0 &= t_0 l_0^3,\\
   M_0 &= 3^{20+40E_0(2Q_0+1)c_0},&
   B_0 &= 2(E_0+M_0+1)+M_0^3.
\end{align*}
If $J(a)=(a+1)a$ and $R(a)=8J^{\circ3}(a)$, the definitions in \cite{degree} give
\[
             D_0=R^{\circ M_0}\big(3(10E_0+2)B_0\big),
\]
where the superscript $\circ$ denotes iteration. This positive integer is far too large for numerical use. The role of \eqref{eq:gain} is to separate the degree dependence of the exponent from the unspecified height constants that enter the threshold.

\section*{Provenance and verification}
\markright{References}
At the contributor's direction, OpenAI Codex investigated Erd\H{o}s's spacing problem in light of recent height inequalities, reviewed the literature, developed the arguments and prepared this revision of \cite{v1} in \LaTeX. The new proof treats \eqref{eq:joint} as an explicit input. Lean~4 checks were made for the rational specialization and the homogeneous degree bound in Appendix~\ref{app:degree}, the unconditional construction of arbitrarily large equality triples with $h=2$, the parity implication of \eqref{eq:sharp}, and selected algebraic steps in the boundary case of Lemma~\ref{lem:poly}. The curve argument and the main spacing theorems have not been formalized.

\end{document}